\documentclass[11pt,a4paper,twoside]{article}
\usepackage[margin=26mm,top=27.2mm,bottom=28.7mm,headheight=16pt,headsep=7mm,footskip=8.5mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\pdfglyphtounicode{integraldisplay}{222B}
\newcommand{\headingfont}{\sffamily\bfseries}
\pdfglyphtounicode{integraltext}{222B}
\pdfglyphtounicode{summationtext}{2211}
\pdfglyphtounicode{summationdisplay}{2211}
\pdfglyphtounicode{producttext}{220F}
\pdfglyphtounicode{productdisplay}{220F}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\pdfglyphtounicode{braceleftbig}{007B}
\pdfglyphtounicode{bracerightbig}{007D}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,titlesec,fancyhdr}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{navy}{HTML}{183653}
\definecolor{teal}{HTML}{006B61}
\definecolor{ink}{HTML}{172432}
\definecolor{pale}{HTML}{ADC4CE}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
 pdfauthor={Adam Henriksson},
 pdftitle={Tate’s semisimplicity conjecture holds in all degrees}}
\titleformat{\section}{\sffamily\bfseries\fontsize{14.4}{17}\selectfont\color{navy}}{\thesection.}{.57em}{}
\titlespacing*{\section}{0pt}{13pt plus 3pt minus 2pt}{6.5pt}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{navy}}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{6.5pt plus 1pt minus 1pt}{.5em}
\newcommand{\running}[1]{{\sffamily\fontsize{10}{11}\selectfont\color{navy}#1}}
\newcommand{\pagenum}{{\sffamily\fontsize{10}{11}\selectfont\color{teal}\thepage}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\pagenum}}
\usepackage{bm}
\hypersetup{pdfsubject={Galois representations on rational étale cohomology over finitely generated fields}}
\newcommand{\claim}[1]{\par\addvspace{6pt}\noindent\textbf{\color{navy}#1}\enspace\ignorespaces}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\et}{\text{\'et}}
\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}

\newcommand{\code}[1]{{\small\ttfamily #1}}
\begin{document}
\color{ink}
\fontsize{10.95}{14}\selectfont
\setlength{\abovedisplayskip}{8.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8.5pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{2pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt}
\thispagestyle{first}
\begingroup\centering
\vspace*{-2.4pt}
{\headingfont\fontsize{17.065}{21}\selectfont\color{navy}Tate’s semisimplicity conjecture\\holds in all degrees\par}
\vspace{14pt}
{\fontsize{12.2}{14.2}\selectfont\color{navy}Adam Henriksson\par}
{\sffamily\fontsize{10}{12.5}\selectfont\color{teal}Revised December 30, 2026\par}
\endgroup
\vspace{21pt}

{\fontsize{10.75}{13.75}\selectfont
\noindent\textbf{\fontsize{10.75}{13.75}\selectfont\color{navy}Abstract.}\enspace
Let $X$ be smooth and projective over a finitely generated field $k$ and
let $\ell$ be a prime invertible in $k$. We show that the Galois action on
$H^i_{\et}(X_{\bar k},\Q_\ell)$ is semisimple for every $i$. In the finite
field case we pass to a finite extension and lift the affine complement
of a smooth hyperplane section to characteristic zero. A smooth projective
compactification of the lift may have bad reduction along the boundary.
We show that it suffices to exclude nontrivial Jordan blocks at one
eigenvalue of Frobenius on the inertia invariants in middle degree.
We present a computer-assisted proof, \hyperlink{formal}{verified in Lean}.
The results have not been independently reviewed.
\par}
\vspace{3pt}

\section{Introduction}\label{sec:1}
Let $X$ be smooth and projective over a finite field $\F_q$.
For $\ell\nmid q$, is geometric Frobenius $F$ diagonalizable over
$\overline{\Q}_\ell$ on each $\ell$-adic cohomology group of $X$?
By the trace formula and purity \cite{r8}, the point counts over all finite
extensions of $\F_q$ determine the characteristic polynomials of $F$.
In general a characteristic polynomial does not determine the Jordan
blocks. For example, the $r$th powers of
\[
  \begin{pmatrix}q&0\\0&q\end{pmatrix}
  \qquad\text{and}\qquad
  \begin{pmatrix}q&1\\0&q\end{pmatrix}
\]
both have trace $2q^r$ for every $r\ge 1$. The kernel of $F-q$ has
dimension two in the first case and one in the second. We shall count
blocks of size at least two by comparing the kernels of $F-q$ and $(F-q)^2$.

For a field $k$ with algebraic closure $\bar k$, write
$G_k=\Gal(\bar k/k)$ and put
\[
  H^i(X)=H^i_{\et}(X_{\bar k},\Q_\ell)
  =\left(\varprojlim_n H^i_{\et}(X_{\bar k},\Z/\ell^n\Z)\right)
  \otimes_{\Z_\ell}\Q_\ell.
\]

\par\phantomsection\label{res:1}\claim{Theorem 1.} Let $k$ be a field finitely generated over its prime field,
$X$ a smooth projective scheme over $k$ and $\ell$ a prime different from
$\operatorname{char} k$. For every $i\ge 0$, each $G_k$-invariant subspace
of $H^i(X)$ has a $G_k$-invariant complement.

This is the semisimplicity conjecture (S) in the notation of Moonen \cite{r16}.
Surjectivity of the cycle class map onto the invariant classes is a
separate question. Fu \cite{r10} reduced the positive characteristic case to
finite fields. By duality and the K\"unneth formula one can then restrict
attention to the eigenvalue $q^a$ in degree $2a$ on products.

Two arithmetic results enter the proof. OpenAI's comparison theorem \cite{r17}
gives semisimplicity over number fields. The local Frobenius theorem in
\cite{r7} applies to the cohomology of a smooth projective variety over a number
field even at a place of bad reduction. The difficulty in applying it over
a finite field is that we cannot assume that $X$ lifts to characteristic zero.

After a finite extension we choose a smooth hyperplane section $H$ and
lift $X\setminus H$. We recover the middle cohomology classes vanishing
on $H$ by comparing two compactifications of this open set. For a
geometrically integral surface with $H$ geometrically connected, these are
the classes in $H^2(X)$ orthogonal to the hyperplane class.

\newpage
Sections~\hyperref[sec:2]{2}--\hyperref[sec:4]{4} describe the proof of Theorem~\hyperref[res:1]{1}. We then ask how much of
each arithmetic result is needed. Sections~\hyperref[sec:5]{5} and~\hyperref[sec:6]{6} give a second argument
in positive characteristic. Here we need the local condition only for
absolutely irreducible primitive middle cohomology of hypersurfaces.
Section~\hyperref[sec:7]{7} gives a criterion in characteristic zero using comparison at 2
and a common space of linear relations at all primes.

\section{Number fields and local Frobenius}\label{sec:2}
\paragraph{The number field case.}
Let $K$ be a number field and choose an embedding $K\hookrightarrow\mathbb{C}$.
Fix $i$ and a smooth projective $X/K$. We use the
\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/Proofs/PeriodComparison.lean#L558-L561}{comparison theorem} of OpenAI \cite{r17} in the case of one variety.
We describe the two parts of the theorem that are needed.

The first supplies \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/MumfordTate/Realization/Actual.lean#L92-L98}{a geometric system of realizations} of the
cohomology in degree $i$. Its Betti weight filtration is the usual one,
and its $\ell$-adic matrices give the \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/MumfordTate/H/CIFiber.lean#L72-L93}{Galois action by pullback}
on $H^i(X)$. The second gives \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/MumfordTate/G/ConclusionDefs.lean#L115-L122}{semisimplicity at every prime}
for a geometric system pure of a single weight. In the case at hand the
smooth projective weight bounds give
\[
  W_{i-1}H^i_{\mathrm{B}}(X(\mathbb{C}),\Q)=0,\qquad
  W_i H^i_{\mathrm{B}}(X(\mathbb{C}),\Q)=H^i_{\mathrm{B}}(X(\mathbb{C}),\Q).
\]
Thus the system is pure of weight $i$. The comparison at each finite
coefficient level respects pullback by isomorphisms and commutes with
reduction of the coefficients. Passing to the inverse limit and inverting
$\ell$ identifies the semisimple action in the chosen basis with the action
on $H^i(X)$.

\paragraph{Specialization.}
It remains to pass from number fields to finitely generated fields of
characteristic zero. We give the argument since a finite quotient suffices
even when the image of the representation is infinite. This is Serre's
specialization argument \cite[\S10.6]{r21}, used by Moonen \cite{r16}.

Spread out $X/k$ to a smooth projective family over a normal integral
affine variety $S$ over $\Q$ with function field $k$. For fixed $i$ and
$\ell$, smooth proper base change gives a lisse sheaf on $S$. Write $G$
for the image of $\pi_1(S)$ on a geometric generic stalk $V$. This is
also the image of $G_k$ since $S$ is normal. Choose $g_1,\ldots,g_s$ in
$G$ which form a basis for its linear span in $\End(V)$. Linear
independence is open. Hence there is an open normal subgroup $N$ of $G$
such that every choice $g'_j\in g_jN$ is still a basis of the span.

Consider the connected finite \'etale cover of $S$ corresponding to $G/N$.
After shrinking $S$, Noether normalization gives a finite \'etale map
from $S$ onto an open subset of affine space. Here we use separability in
characteristic zero. By Hilbert irreducibility \cite{r22} the composite has a
connected fibre over a rational point. Its image in $S$ is a single
closed point $s$, and the cover has connected fibre over $s$. After
identifying the stalks, the image of $G_{\kappa(s)}$ therefore maps onto
$G/N$. Its matrices span the same algebra as $G$. In dimension zero we
can take $s$ to be the original point.

Let $W$ be a $G$-invariant subspace of $V$. Since $\kappa(s)$ is a number
field, there is a projection onto $W$ commuting with the action at $s$.
It commutes with the span of that action and hence with $G$. Its kernel
is the required complement.

\paragraph{The local condition.}
We say that an endomorphism $T$ is \emph{semisimple at $\lambda$} if
\[
  \ker\bigl((T-\lambda)^2\bigr)=\ker(T-\lambda).
  \tag{1}\label{eq:1}
\]
This holds precisely when there is no Jordan block of size at least two
at $\lambda$. It passes to stable subquotients, as is seen from the
minimal polynomial.

\newpage
Let $K$ be a number field and let $Z/K$ be smooth, projective and geometrically integral of
dimension $2a>0$. At a finite place $v\nmid\ell$ write $I_v$ for inertia, $q_v$ for the residue field size and
$F_v$ for geometric Frobenius on the inertia invariants. We need this consequence of \cite{r7}.
\[
  F_v \text{ is semisimple at } q_v^a \text{ on } H^{2a}(Z)^{I_v}. \tag{2}\label{eq:2}
\]
The assertion includes primes of bad reduction. For the local semisimplicity question in this
generality see Betts and Litt \cite[Conjecture 1.2]{r6}.

To deduce \eqref{eq:2}, we use the fourth part of the \href{https://github.com/constantterm/gln/blob/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/Results/Main.lean#L203-L206}{weight--monodromy theorem} of \cite{r7}. It gives the
following \href{https://github.com/constantterm/gln/blob/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/Results/AllFields/Descent/Statement.lean#L139-L146}{local assertion} for a continuous, globally semisimple $\overline{\Q}_\ell$-representation $\rho$ of $G_K$ which
is unramified outside finitely many places and de Rham above $\ell$. Fix a prolongation of $v$ to
$\bar K$. For every element $g$ of the decomposition group inducing $x\mapsto x^{q_v}$ on $\overline{\kappa(v)}$, the \href{https://github.com/constantterm/gln/blob/2e2c0bfdd88ec0fd0bc137d3b503558aeb2d7474/Results/AllFields/Descent/Statement.lean#L102-L117}{operator
$\rho(g^{-1})$} itself is semisimple. Bounds on the weights of the graded pieces alone would leave open
the possibility of a nontrivial Jordan block.

Apply this to $H^{2a}(Z)$ after extension of scalars. Global semisimplicity follows from the
number field case just proved and separability of semisimple algebras in characteristic zero.
Smooth proper base change gives finite ramification, and the de Rham comparison theorem
gives the condition above $\ell$ \cite{r4,r17}. The element $g$ normalizes inertia, so its inverse preserves
the invariant subspace. Restricting to that subspace and descending the kernel equality to $\Q_\ell$
proves \eqref{eq:2}.

\section{Lifting the complement of a hyperplane section}\label{sec:3}

Fix a finite field $\F_q$. In geometric cup products we suppress Tate twists. Thus a hyperplane
class, regarded as an untwisted class in degree two, transforms by $q$ under geometric Frobenius.
After extension of the field to $\F_{q^r}$ the operator is $F^r$.

\paragraph{Geometric semisimplicity.}
We shall use the fact that the cohomology of a smooth projective
family over a smooth connected variety over a finite field is semisimple under the geometric
fundamental group. This follows from purity and Deligne's geometric semisimplicity theorem \cite[3.3.9 and 3.4.1]{r8}. For example, a representation coming from the field of constants is trivial on
the geometric group even if Frobenius has a nontrivial Jordan block.

We give the trace argument, beginning with the reduction to a curve. Work over the full
field of constants of the base $S$. Write $G=\pi_1(S)$ and let $H$ be the kernel of the degree map
$G\to\widehat{\Z}$. We may assume $\dim S>0$. As in Section~\hyperref[sec:2]{2}, choose an open normal subgroup $N$ of $G$
so small that any subgroup of $H$ mapping onto $H/(H\cap N)$ has the same linear span as $H$ in
the given representation. Put $m=[G:N]$.

Apply Hilbert irreducibility over a global function field to the finite quotient given jointly
by $G/N$ and the degree modulo $m$. More explicitly, choose a separating transcendence basis of
the function field of $S$ and retain the first parameter $t$. Over the field of rational functions in
$t$, specialize the other parameters as in Section~\hyperref[sec:2]{2}, keeping the corresponding cover connected.
The closure of the resulting closed point of the generic fibre is a curve in $S$. Write $T\subset G$ for
the image of the fundamental group of a smooth open of its normalization. Then $T$ surjects
onto the joint quotient.

We check that the geometric image $T\cap H$ has the required span. Write $\deg T=e\widehat{\Z}$. Since
$\deg T$ maps onto $\Z/m\Z$, we have $(e,m)=1$. Given $h\in H$, choose $x\in T$ congruent to $h$
modulo $N$ with $\deg x$ divisible by $m$. Then $(\deg x)/m\in e\widehat{\Z}$. Take $y\in T$ of this degree. Now
$xy^{-m}$ belongs to $T\cap H$ and represents $h$ modulo $N$. Thus semisimplicity on the curve suffices.

\newpage
A separating parameter on the curve gives, after shrinking, a finite \'etale map onto an open
set $D(t)\ne 0$ of the affine line over $\F_p$. Now use the map
\[
  t\longmapsto t+D(t)^{-p}.
\]
It is finite \'etale from this open set onto $\mathbb{A}^1$. Its derivative is $1$, and its poles are precisely the
missing points and infinity. For each finite \'etale map the direct image is pure of the same
weight. On pulling it back, the original system occurs as a direct summand. Here we use
that restriction to a subgroup of finite index preserves semisimplicity in characteristic zero, by
Clifford theory and averaging.

For a pure lisse sheaf $E$ of weight zero on the affine line, write $E_{\mathrm{geom}}$ for its geometric
coinvariants. The trace formula and duality on the punctured line give
\[
  \sum_{x\in\F_{p^r}^{\times}} \operatorname{tr}(F_x\mid E)
  =p^r\operatorname{tr}(F^r\mid E_{\mathrm{geom}})-\sum_{b\in B}b^r.
\]
Here $F_x$ is geometric Frobenius over $\F_{p^r}$, $F$ is geometric Frobenius on the coinvariants, and $B$
is the multiset of eigenvalues on $H_c^1(\mathbb{G}_{m,\overline{\F}_p},E)$. In a complex embedding $|b|<p$ by the weight
bound \cite[3.3.4]{r8}. On dividing by $p^r$ the error tends to zero, while the leading term is a sum of
powers of numbers of absolute value one, since the coinvariants are a quotient of the stalk at $0$.
To recover the multiplicity of such a number $z$, multiply the normalized sum by $z^{-r}$, average
over $1\le r\le n$ and let $n$ tend to infinity. For each other eigenvalue $z'$ the powers of $z'/z$
have mean zero. Applied to the dual system this determines the dimension of the geometric
invariants from the local characteristic polynomials.

To see why this gives a splitting, let $U$ be an arithmetically invariant subspace of a pure
system $V$ and choose a linear retraction $P:V\to U$. Put $D=\Hom(V/U,U)$. The cocycle
$c(g)=gPg^{-1}-P$ takes values in $D$. It defines an action $g(u,t)=(gu+tc(g),t)$ on $D\oplus\Q_\ell$.
This extension of the trivial system by $D$ has weight zero and the same local characteristic
polynomials as the split system $D\oplus\Q_\ell$. The two spaces of geometric invariants have the same
dimension, so $1$ has a geometrically fixed lift in the extension. If $(u,1)$ is such a lift, $P+u$
is a geometric retraction, where $u$ is composed with $V\to V/U$. Take for $U$ the sum of the
geometrically simple submodules of $V$. Normality makes $U$ arithmetically invariant. A nonzero
kernel of the corrected retraction would contain a geometrically simple submodule disjoint from
$U$, which is impossible.

\paragraph{One case of hard Lefschetz.}
Let $A$ be smooth, projective and geometrically integral of odd
dimension $e$ and let $h$ be a hyperplane class. We need the isomorphism
\[
  h:H^{e-1}(A)\longrightarrow H^{e+1}(A)(1). \tag{3}\label{eq:3}
\]
This is a special case of Deligne's hard Lefschetz theorem \cite[Th\'eor\`eme 4.1.1]{r8}. Here is a proof
using a pencil and the geometric semisimplicity just discussed.

For $e=1$ the degree of the hyperplane section is nonzero and both spaces have dimension
one. Suppose $e>1$, put $m=e-1$ and let $hv=0$ for $v\in H^m(A)$. Over a finite extension
choose a smooth divisor $M$ in $A\times\mathbb{P}^1$ in the Segre embedding such that its fibre $D$ at $0$ is
smooth. Both smoothness conditions are open and hold for a general section by Bertini. The
fibre $D$ is a hyperplane section of $A$, and the projection $p:M\to\mathbb{P}^1$ is smooth near $0$ by
transversality and properness. Write $w$ for the pullback of $v$ to $M$ and $\gamma$ for the class of a point
on the line. Then
\[
  p^*\gamma\smile w=0.
\]
\newpage
\noindent Indeed, every class of degree $m$ on $M$ comes from the product by weak Lefschetz. Pairing with
any such class amounts to integrating on the product against $[M]=h+\gamma$, where we use the
same letters for the two pullbacks. Both terms vanish since $hv=0$ and $\gamma^2=0$.

It remains to show that $w$ restricts to zero on $D$. Work over the geometric line and first use
rational coefficients. The only possible differential into $H^2(\mathbb{P}^1,R^mp_*\Q_\ell)$ in the Leray spectral
sequence is
\[
  d_2:H^0(\mathbb{P}^1,R^{m+1}p_*\Q_\ell)\longrightarrow H^2(\mathbb{P}^1,R^mp_*\Q_\ell).
\]
Write $\bar w$ for the section of $R^mp_*\Q_\ell$ defined by $w$. The product $\gamma\smile\bar w$ must be in the image of
$d_2$, since its image in the associated graded group is zero. The source of $d_2$ has weights at most
$m+1$. Indeed, evaluation at one point of the smooth open and at the finitely many remaining
points is injective, and every fibre is proper. Over a common finite extension the evaluation
points are rational and the maps commute with Frobenius. The image of $H^2(\mathbb{P}^1)\otimes H^m(M)$
has weight $m+2$. These subspaces have zero intersection, whence $\gamma\smile\bar w=0$.

If the restriction of $w$ to the geometric generic fibre were nonzero, it would be a nonzero invariant
vector. Geometric semisimplicity on the smooth open would give an invariant functional
taking it to $1$. For the open immersion $j$ the functional extends by
\[
  R^mp_*\Q_\ell\longrightarrow j_*j^*R^mp_*\Q_\ell\longrightarrow j_*\Q_\ell=\Q_\ell.
\]
It would take $\gamma\smile\bar w$ to $\gamma$, a contradiction. Thus $w|_D=0$ by smooth proper base change.
Weak Lefschetz for $D\subset A$ gives $v=0$. Duality now proves \eqref{eq:3}.

Here is the same step with finite coefficients. Clear denominators in $w$, multiplying further
by a power of $\ell$ so that $p^*\gamma\smile w=0$ integrally. Put $K_n=Rp_*(\Z/\ell^n\Z)$. The reduction of $w$
lifts uniquely in degree $m$ to $\tau_{\le m}K_n$. Cup this lift with $\gamma$. Since the product vanishes on $M$,
the truncation triangle shows that the product in degree $m+2$ of $\tau_{\le m}K_n$ is the connecting
image of a section of $R^{m+1}p_*(\Z/\ell^n\Z)$.

Consider all pairs of classes and sections satisfying this equation. Compatible choices exist by
finiteness at each level. After taking inverse limits and inverting $\ell$, the characteristic polynomial
on the class coordinate, including the factor from $\gamma$, is relatively prime to those on the fibre
evaluations by the weight bounds above. By B\'ezout's identity a polynomial in Frobenius acts
as the identity on the first coordinate and kills all the evaluations. Clearing denominators once
more, we obtain a fixed $b\ge 0$ such that the truncated product for $\ell^bw$ vanishes at every level.
This avoids choosing a Frobenius-equivariant preimage.

\paragraph{The middle pairing.}
Let $X$ be smooth, projective and geometrically integral of dimension
$d=2a>0$. After a finite extension choose a smooth geometrically integral hyperplane section
$H$. Put
\[
  U=X\setminus H,\qquad K_X=\ker\bigl(H^d(X)\longrightarrow H^d(H)\bigr)
\]
and let $h$ be the class of $H$. The restriction of $h$ to $H$ is again a hyperplane class. Weak
Lefschetz gives a surjection in degree $d-2$ from $X$ to $H$. Applying \eqref{eq:3} to $H$ shows that
\[
  H^d(X)=K_X+hH^{d-2}(X)(-1). \tag{4}\label{eq:4}
\]
For $x\in K_X$ we have $hx=0$ by the projection formula for $H\hookrightarrow X$. Thus the two spaces on
the right are orthogonal. If $x\in K_X$ pairs to zero with $K_X$, it pairs to zero with all of $H^d(X)$,
so $x=0$. In particular the pairing on $K_X$ is nondegenerate.

\newpage
\paragraph{Two compactifications.}
We shall realize $K_X$ as a quotient of a subspace of the inertia
invariants in \eqref{eq:2}. Here the fact that $U$ is affine is essential.

Continue to write $\F_q$ for the enlarged field. To obtain a number field with residue field $\F_q$,
lift a monic irreducible polynomial defining $\F_q$ over its prime field to a monic polynomial over
$\Z$ and adjoin a root. The reduction is separable. By \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/PeriodRelations/FinitePlaces/Tubes/SmoothLifting.lean#L230-L236}{smooth affine lifting} \cite{r1,r17,r25}, $U$ lifts to
a smooth affine scheme over the local ring of a number field at the chosen place, allowing finite
extension. After a further extension we may assume that the geometric generic components
are defined over the field. The total space is regular. Its components are disjoint, and the
connected special fibre meets only one of them. Keeping that component gives a geometrically
integral generic fibre.

By resolution of singularities in characteristic zero \cite{r14}, the generic open has a smooth
projective compactification $Z$ with an ample divisor supported on the boundary. Indeed, start
with a projective closure with hyperplane boundary and resolve away from the open. At each
blowup one can subtract the exceptional divisor from a sufficiently large multiple of the pullback
of the previous ample boundary divisor.

We explain why $Z$ has a projective model containing the affine lift. Use a high multiple of
the boundary divisor to embed $Z$ and let its defining section be the first coordinate. Choose
generators of the coordinate ring of the affine lift. Multiplying their generic restrictions by the
first coordinate gives regular sections if the multiple is large enough, since this clears all their
poles. Add these sections to the embedding. Multiply the other affine coordinate functions by
nonzero scalars in the base ring to clear denominators on the lift. The resulting coordinates
still embed $Z$ on the generic fibre, and the added generators give a closed immersion of the lift
in the first affine chart. Its schematic closure in projective space is the required model.

Write $Y$ for the special fibre and $B=Y\setminus U$. The model is smooth along $U$. The special
fibre $Y$ may be reducible.

Let $T$ be the closure of the graph of the identification of the two copies of $U$ in $X\times Y$. The
two projections $\alpha:T\to X$ and $\beta:T\to Y$ are proper and are isomorphisms over $U$. In each
degree consider all pairs
\[
  \mathcal{P}_i=\{(x,y)\in H^i(X)\oplus H^i(Y):x|_H=0,\ y|_B=0,\ \alpha^*x=\beta^*y\}.
\]
Each projection maps onto the corresponding kernel of restriction. Indeed, a class vanishing
on the boundary comes from $H_c^i(U)$ by localization. Its image in the other compactification
gives a matching class since both pullbacks to $T$ are the image of the same class with compact
support.

\paragraph{Specialization in top degree.}
Write $Q$ for the final residue field size. Nearby cycles and
proper base change \cite[Expos\'e XIII]{r24} give a Frobenius-equivariant ring map
\[
  s:H^*(Y)\longrightarrow H^*(Z)^{I_v}.
\]
We first show that for $(x,y)\in\mathcal{P}_{2d}$,
\[
  s(y)=0\quad\Longrightarrow\quad x=0. \tag{5}\label{eq:5}
\]
If $(0,y)$ is a pair, then $y$ vanishes on $B$ and pulls back to zero on $T$. Proper excision for the
square with closed sets $B$ and $\beta^{-1}B$ gives the exact sequence
\[
  H^{2d-1}(\beta^{-1}B)\longrightarrow H^{2d}(Y)\longrightarrow H^{2d}(T)\oplus H^{2d}(B).
\]
The first term has weights at most $2d-1$ by properness \cite[3.3.4]{r8}. On $H^{2d}(Z)$ Frobenius acts
by $Q^d$. Consequently $s(y)=0$ whenever $(0,y)$ is a pair.

\newpage
Choose a point of $U(\overline{\F}_Q)$. Smoothness lifts it to a section over
the strict henselization of the base. Its supported class gives $y_0\in
H^{2d}(Y)$ vanishing on $B$, and $s(y_0)$ is the class of a point of $Z$,
hence nonzero. Match $y_0$ with $x_0$. By the preceding paragraph $x_0\ne 0$.
Given any pair $(x,y)$ in top degree, write $x=cx_0$ since $H^{2d}(X)$ has
dimension one. Applying the same argument to $(0,y-cy_0)$ gives
$s(y)=c\,s(y_0)$. This proves \eqref{eq:5} without any assumption on the dimension of
$H^{2d}(Y)$.

Now suppose $(x,y)\in\mathcal{P}_d$ and $s(y)=0$. Cup with any other pair
$(x',y')\in\mathcal{P}_d$. The resulting pair is in $\mathcal{P}_{2d}$ and
$s(yy')=0$. By \eqref{eq:5}, $xx'=0$. As $x'$ runs over $K_X$, nondegeneracy gives
$x=0$. We have proved that
\[
  s(\operatorname{pr}_2\mathcal{P}_d)\longrightarrow K_X,\qquad
  s(y)\longmapsto x
  \tag{6}\label{eq:6}
\]
is well defined, surjective and Frobenius-equivariant. In particular Frobenius
is semisimple at $Q^a$ on $K_X$ by \eqref{eq:2}.

\section{One eigenvalue and all degrees}\label{sec:4}
For a smooth projective $X/\F_q$, integers $i\ge 0$ and $r>0$, set
\[
  b_i(X,r)=\dim(\ker N\cap\im N),\qquad
  N=F^r-q^{ri}\quad\text{on }H^{2i}(X).
\]
The map $N:\ker N^2\to\ker N\cap\im N$ is onto with kernel $\ker N$. Thus
$b_i$ counts the Jordan blocks of size at least two at $q^{ri}$, each such
block once. The count is additive on direct sums. It cannot increase on
passing to a stable subspace, and the same holds for a quotient by dualizing.
We set $b_i=0$ outside the range $0\le i\le\dim X$.

If $X$ is geometrically integral of dimension $2a>0$, the preceding section
gives an $r>0$ for which
\[
  b_a(X,r)\le b_{a-1}(X,r).
  \tag{7}\label{eq:7}
\]
Indeed, use the field over which the construction was made, so $Q=q^r$. By \eqref{eq:4}
the middle cohomology is a quotient of $K_X\oplus H^{2a-2}(X)(-1)$. The first
summand contributes zero by \eqref{eq:6}, and the twist on the second multiplies the
eigenvalue by $Q$.

\paragraph{Products with a projective line.}
The integer $r$ in \eqref{eq:7} may vary with the variety. We apply the inequality just
once, to a product of sufficiently large dimension.

Let $X$ now have arbitrary dimension $c$ and still be geometrically integral.
Put
\[
  n=2(c^2+1)+c,\qquad j=c^2+1+c,\qquad X_t=X\times(\mathbb{P}^1)^t.
\]
Then $\dim X_n=2j$. Choose $r$ by \eqref{eq:7} for $X_n$ and keep it fixed. Write
$a_t(i)=b_i(X_t,r)$. By K\"unneth,
\[
  a_{t+1}(i)=a_t(i)+a_t(i-1),\qquad
  a_n(s)=\sum_{i=0}^c\binom{n}{s-i}a_0(i).
\]
Poincar\'e duality gives $a_n(j-1)=a_n(j+1)$, since inverse transpose and the
top Tate twist interchange the two eigenvalues and preserve block sizes. Hence
\[
  2a_n(j)\le a_n(j-1)+a_n(j+1).
\]
For $k=j-i$, $0\le i\le c$, the binomial coefficients satisfy the reverse
inequality strictly, since
\[
  2-\frac{\binom{n}{k-1}+\binom{n}{k+1}}{\binom{n}{k}}
  =\frac{n+2-(2k-n)^2}{(k+1)(n-k+1)}>0
\]
where we used $|2k-n|\le c$. Each $a_0(i)$ is nonnegative, so they all vanish.
A nontrivial block at $q^i$ for $F$ would remain nontrivial at $q^{ri}$ for
$F^r$, since $T^r-q^{ri}$ has a simple zero at $q^i$. Thus $b_i(X,1)=0$ for
every $i$.

\newpage
\paragraph{Odd degrees and other eigenvalues.}
Fix $i$ and put $V=H^i(X)$. Poincar\'e duality and K\"unneth give a
Frobenius-stable summand
\[
  \End(V)\simeq H^i(X)\otimes H^{2c-i}(X)(c)\ \subset\ H^{2c}(X\times X)(c).
\]
Consequently conjugation by $F$ is semisimple at $1$ on $\End(V)$. Over
$\overline{\Q}_\ell$, take the endomorphisms of a single generalized
eigenspace and extend them by zero on the others. Conjugation on this subspace
is unipotent, hence trivial. Frobenius therefore commutes with every
endomorphism of the generalized eigenspace, so it is scalar there. This is the
tensor argument of Milne \cite[Remark~8.6]{r15}.

After a finite extension we can apply the argument to each geometric connected
component separately, even if the dimensions differ. Diagonalizability of a
positive power implies diagonalizability of $F$, since $F$ is invertible. The
minimal polynomial over $\Q_\ell$ is therefore square-free, so every
$F$-stable subspace has an $F$-stable complement. Since $F$ generates a dense
subgroup of $G_{\F_q}$, the complement is Galois invariant. This proves
Theorem~\hyperref[res:1]{1} over finite fields.

\paragraph{Finitely generated fields.}
Let $k$ be finitely generated over $\F_p$ with full field of constants $\F_q$.
We recall the argument of Fu \cite{r10}. Spread out $X/k$ over a smooth
geometrically connected variety $S/\F_q$, shrinking $S$ so the family is
smooth and projective. Write $G=\pi_1(S)$, $H=\pi_1(S_{\overline{\F}_q})$ and
let $V$ be the geometric generic stalk of the higher direct image in degree
$i$. The image of $G_k$ is the image of $G$. By purity and geometric
semisimplicity \cite[3.3.9 and 3.4.1]{r8}, $V$ is semisimple under $H$.

Let $W\subset V$ be $G$-invariant. The restriction
\[
  \Hom_H(V,W)\longrightarrow\End_H(W)
\]
is onto. Choose a Frobenius element $\phi$ at a closed point of $S$. Its
action on $V$ is semisimple by the finite field case and smooth proper base
change. Conjugation by $\phi$ is therefore semisimple on the two spaces in the
display, so the identity of $W$ has a $\phi$-fixed lift. This retraction
commutes with $H$ and with $\phi$. The closed subgroup they generate has
finite index in $G$, since the degree of the closed point generates an open
subgroup of the group of constants. Averaging the retraction over cosets gives
a $G$-equivariant retraction and proves Theorem~\hyperref[res:1]{1}.\qed

Equivalently, let $G'$ and $H'$ denote the Zariski closures of the arithmetic
and geometric images. Geometric semisimplicity makes $(H')^\circ$ reductive.
The image of the cyclic group generated by $\phi$ in $G'/H'$ is Zariski dense
up to finite index. Its Zariski closure is an image of a diagonalizable group
over $\overline{\Q}_\ell$, so $(G'/H')^\circ$ is a torus. Thus the unipotent
radical of $(G')^\circ$ lies in $(H')^\circ$ and is normal there. It is
trivial, giving the same conclusion by complete reducibility.

\section{A reduction to hypersurfaces}\label{sec:5}
The lift in Section~\hyperref[sec:3]{3} gave us little control over the smooth projective
variety $Z$ in characteristic zero. We now show how to take $Z$ to be a
hypersurface by first projecting $X$. Fix $\ell$ and consider the following
restriction of \eqref{eq:2}.

\paragraph{(F) Local Frobenius.}
Let $Z/K$ be a smooth projective hypersurface of dimension $2a\ge 2$ over a
number field. Suppose its primitive middle cohomology $V$ is absolutely
irreducible under $G_K$. For every finite place $v\nmid\ell$,
\[
  \ker((F_v-q_v^a)^2)=\ker(F_v-q_v^a)\qquad\text{on }V^{I_v}.
\]

\par\phantomsection\label{res:2}\claim{Theorem~2.} Assume (F). Then the conclusion of Theorem~\hyperref[res:1]{1} holds in
positive characteristic for this $\ell$.

\newpage
In (F) absolute irreducibility already gives the global semisimplicity needed
in the local assertion of \cite{r7}. Theorem~\hyperref[res:2]{2} lets us restrict the local
calculation to this class of representations for every smooth projective $X$
over a finite field.

Scholl \cite{r20}, following an idea of Ayoub \cite{r2}, deformed singular hypersurface
models in his reduction of the Riemann hypothesis over finite fields to smooth
hypersurfaces. In the surface case OpenAI \cite[\S\S8.1 and 8.4]{r19} projected to
$\mathbb{P}^3$ and showed that a Frobenius-fixed class orthogonal to all
divisor classes descends to the singular image. We need to descend the whole
primitive middle cohomology, in arbitrary dimension. Ordered secants allow us
to compare the two pullbacks of a primitive class on a smooth variety of
dimension $d-1$.

Let $X$ be smooth, projective and geometrically integral of dimension $d\ge 2$
over a finite field $k$. We may replace $k$ by a finite extension as in
Section~\hyperref[sec:4]{4}. The construction up to Proposition~\hyperref[res:6]{6} is independent of (F).

Let $L$ be a sufficiently high power of a very ample line bundle and embed $X$
in $\mathbb{P}^N$ by the complete linear system $|L|$. Write $h=c_1(L)$. We
require global sections to separate all geometric finite subschemes of length
at most
\[
  \max\left(4,\,2d+2,\,\binom{d+2}{2}\right).
\]
This follows from relative Serre vanishing for the universal ideals on the
finitely many Hilbert schemes of points. Take $N>2d+1$. As before, we suppress
Tate twists in geometric pairings.

\par\phantomsection\label{res:3}\claim{Proposition~3.} For a general centre $C$ of codimension $d+2$, the
projection $f:X\to\mathbb{P}^{d+1}$ is finite onto a geometrically integral
hypersurface $Y$ with its reduced structure. Moreover,
\[
  P_X=\ker\bigl(h:H^d(X)\longrightarrow H^{d+2}(X)(1)\bigr)
  \ \subseteq\ \im\bigl(f^*:H^d(Y)\longrightarrow H^d(X)\bigr).
\]

The required open conditions can all be met over a finite extension. Since
$\dim C+\dim X=N-2$, a general $C$ misses $X$. Since $f^*\mathcal{O}(1)=L$ is
ample and $f$ is proper, the map to its image is finite. We must show that
primitive classes descend.

\paragraph{Ordered secants.}
For the secant bundle on the Hilbert square in characteristic zero see
Vermeire \cite{r27} and Ullery \cite[\S1]{r26}. We give the ordered construction,
including the calculation in characteristic two.

Let $B=\operatorname{Bl}_\Delta(X\times X)$, write $E$ for its exceptional
divisor and let $p_i:B\to X$ be the two projections. On $B$ consider the
rank-two vector bundle
\[
  F=\ker\Bigl(p_1^*L\oplus p_2^*L\xrightarrow{\text{difference}}(p_1^*L)|_E\Bigr)
\]
where the target is extended by zero. The restrictions of the two bundles to
$E$ are canonically identified. Projection onto the first coordinate gives
\[
  0\longrightarrow p_2^*L(-E)\longrightarrow F\longrightarrow p_1^*L\longrightarrow 0.
  \tag{8}\label{eq:8}
\]
Locally at $E$ the two coordinates on $F$ are the first value and the
difference of the two values divided by a local equation of $E$. Thus
evaluation of sections surjects onto $F$, including on $E$, where the
coordinates record a value and a directional derivative.

Put $\pi:T=\mathbb{P}_B(F)\to B$, using one-dimensional quotients, and
$\xi=c_1(\mathcal{O}_T(1))$. The sections define
\[
  a:T\longrightarrow\mathbb{P}^N,\qquad m=\dim T=2d+1.
\]
\newpage
\noindent A fibre of $\pi$ maps isomorphically to the line spanned by the ordered pair,
or to the tangent line of the indicated direction on $E$. We keep the ordering
even in characteristic two.

The restriction of $a$ over $\mathbb{P}^N\setminus X$ is finite. Indeed, the
union of two distinct length-two subschemes has length at most four. By
separation, their spanning lines meet only in the span of their
scheme-theoretic intersection, which is empty or a point of $X$. There are at
most two orderings of a given pair and just one point of $B$ for a given
tangent direction. This proves quasi-finiteness away from $X$, and properness
gives finiteness.

Let $r=d+2$ and $D=a^{-1}(C)$. The two maps $D\to X$ induced by $p_1,p_2$ have
equal composites to $Y$. In fact, a chord through two distinct points outside
$C$ meets $C$ precisely when the two projected points agree.
Scheme-theoretically the evaluation of the $r$ projecting sections on $D$
factors through the kernel line of $\pi^*F\to\mathcal{O}_T(1)$, and each point
evaluation is nonzero on that line since $C$ misses $X$. Thus the two
projective evaluations agree. In particular
\[
  X\sqcup D\longrightarrow X\times_Y X
  \tag{9}\label{eq:9}
\]
is proper and surjective, using the diagonal on $X$.

\par\phantomsection\label{res:4}\claim{Lemma 4.} For a general $C$, the scheme $D$ is smooth of pure dimension
$d-1$ if nonempty, and its cycle class on $T$ is $\xi^r$.

\begin{proof}
Off $\pi^{-1}E$ and over $\mathbb{P}^N\setminus X$, the differential of $a$
has rank $m$. In local trivializations the chord is a linear combination of
two point evaluations with both coefficients nonzero. Varying both points and
the ratio of the coefficients gives full rank since the two first
infinitesimal neighbourhoods impose $2d+2$ independent conditions.

On $\pi^{-1}E$ above the same open set, the differential on the \emph{full}
tangent space has rank at least $2d$. Use formal coordinates centred at the
point, trivialize $L$, and write an ordered pair as $x,x+tv$ in a blowup chart
with $v_1=1$. At the point in question $x=0$, $t=0$ and $v=e_1$. A
representative of the image is the functional
\[
  s\longmapsto b\,s(x)+\frac{s(x+tv)-s(x)}{t}.
  \tag{10}\label{eq:10}
\]
The quotient is a divided difference of power series. It is defined at $t=0$.
Choose sections with second jets
\[
  x_1,\quad 1,\quad x_j\ (j>1),\quad x_1x_j\ (j>1),\quad x_1^2.
\]
Terms of order at least three make no contribution to the differential. The
first coordinate has value one, so normalize by it. Restrict the differential
to the columns $b$, $v_j$ for $j>1$, $x_j$ for $j>1$, and $t$. The normalizing
coordinate has zero derivative in these columns. The remaining rows in the
displayed order form an upper triangular minor with diagonal entries one. In
particular the divided difference of $x_1^2$ is $2x_1+t$, so the derivative
with respect to $t$ is $1$ even in characteristic two.

For a fixed point of differential rank $b'\ge r$, the vanishing of the $r$
linear forms at its image imposes $r$ independent conditions. Among these
tuples the failure of independent pullback differentials imposes $b'-r+1$
further conditions, by the rank formula for matrices. The total codimension
$b'+1$ exceeds the dimension of the stratum in both cases. Off $\pi^{-1}E$ the
rank is $m$, and on $\pi^{-1}E$ it is at least $2d$, the dimension of that
divisor. Thus for a general tuple the differentials are independent at every
point of $D$. This gives smoothness, the expected codimension and the complete
intersection class.
\end{proof}

The pairing on $D$ will reduce the question about a class in degree $d$ to one
about classes in degree $d-2$. We first show that all the latter classes come
from $T$.

\newpage
\par\phantomsection\label{res:5}\claim{Lemma 5.} Restriction $H^{d-2}(T)\to H^{d-2}(D)$ is surjective.

\begin{proof}
Work over the algebraic closure. Set $K=Ra_*\Q_\ell[m]$ on $\mathbb{P}^N$.
The complex $K$ is pure, since $T$ is smooth and $a$ is proper.
By the geometric decomposition theorem \cite[5.1.14 and 5.4.5]{r5},
$A={}^{p}\!H^0(K)$ admits a summand inclusion $A\to K$.
On $\mathbb{P}^N\setminus X$ the source of the finite map is smooth of
dimension $m$ and finite direct image is perverse exact.
Thus that inclusion becomes an isomorphism there.

Put $U=\mathbb{P}^N\setminus C$. The $r$ linear forms defining $C$ give $r$
affine opens covering $U$, with every nonempty intersection affine.
On any such intersection $V$, Artin vanishing \cite[4.1.1--4.1.3]{r5} gives
$H_c^j(V,A)=0$ for $j<0$. Compactly supported Mayer--Vietoris gives
\[
  H_c^j(U,A)=0 \qquad (j<1-r).
\]
Indeed, when one adds the last open, its intersection with the preceding
union is covered by $r-1$ such opens and occurs in degree $j+1$ in the
vanishing argument. This proves the bound by induction.

Take $j=-r-1$. Localization gives an isomorphism
$H^j(\mathbb{P}^N,A)\to H^j(C,A|_C)$, since both $j$ and $j+1$ are
below $1-r$. The right side maps isomorphically to $H^j(C,K|_C)$ since
$C$ misses $X$. By naturality and proper base change, restriction for
$K$ is therefore surjective in degree $j$. This is the assertion, since
$m+j=d-2$. The splitting is only used over the algebraic closure.
Surjectivity can be checked after extending the coefficients to
$\overline{\Q}_\ell$.
\end{proof}

\paragraph{Primitive classes on the double locus.}
Put $h_i=p_i^*h$ on $B$. We use the same letters for the maps and classes
pulled back to $T$. Fix $\alpha\in P_X$ and set
$\delta=p_1^*\alpha-p_2^*\alpha$. We claim $\delta|_D=0$.
If $D$ is nonempty, Poincar\'e duality on $D$ and Lemmas~4 and~5 reduce
the claim to
\[
  \int_T \delta\,\beta\,\xi^{d+2}=0 \qquad (\beta\in H^{d-2}(T)).
  \tag{11}\label{eq:11}
\]
By the projective bundle and blowup formulas and K\"unneth, it suffices
to treat classes $\beta$ in the image of the Gysin map from $\pi^{-1}E$
and classes of the form $\xi^k p_1^*u\,p_2^*v$, $k=0,1$. For the
exceptional terms the assertion follows from $\delta|_{\pi^{-1}E}=0$
and the projection formula.

For the other terms, writing $e=[E]$, we have by \eqref{eq:8}
\[
  \pi_*(\xi^{d+2+k})=\sum_{i+j=d+1+k} h_1^i(h_2-e)^j.
  \tag{12}\label{eq:12}
\]
Indeed, for the quotient convention $\pi_*1=0$, $\pi_*\xi=1$ and
$(\xi-h_1)(\xi-h_2+e)=0$, which gives the formula by recurrence.
All terms containing $e$ vanish against the difference of pullbacks,
again by restriction to $E$. Since $B\to X\times X$ has degree one,
we can evaluate the remaining integral on $X\times X$. In the first half
of the difference, a positive exponent $i$ kills $\alpha$ by primitivity,
and $i=0$ implies $j>d$. The other half vanishes by the same argument
with the two factors exchanged. This proves \eqref{eq:11}.

\begin{proof}[{Proof of Proposition~3}]
We return to a finite field over which the construction is defined.
Recall that for a proper surjection $W\to V$ of proper schemes over this
field the kernel of $H^d(V)\to H^d(W)$ has weights at most $d-1$.
Indeed the proper descent spectral sequence \cite{r23}
\[
  E_1^{i,j}=H^j(W^{\times_V(i+1)}) \ \Longrightarrow\ H^{i+j}(V)
\]
has weights at most $j$ in row $j$ by properness and Weil II \cite[3.3.4]{r8}.
The kernel is filtered by terms of total degree $d$ in positive columns.

\newpage
Apply this to \eqref{eq:9}. The difference of the two pullbacks from $P_X$ to
$H^d(X\times_Y X)$ vanishes upon further pullback to $X\sqcup D$.
Its image is a quotient of a space pure of weight $d$, so it vanishes.
This use of weights does not require diagonalizability.

Now apply the same spectral sequence to $X\to Y$. The classes of $P_X$
survive the first differential by the preceding paragraph. Every later
target from $(0,d)$ has weights at most $d-1$, and no differential
enters the zeroth column. Hence $P_X$ lies in the image of the edge map
$H^d(Y)\to H^d(X)$, as required.
\end{proof}

\section{Smoothing the singular image}\label{sec:6}
Let $Y$ be the hypersurface of Proposition~\hyperref[res:3]{3}. Choose a number field $K$
and a place $v$ with the prescribed residue field as in Section~\hyperref[sec:3]{3}.
Lift the equation of $Y$ over $\mathcal{O}_{K,v}$ to one of the same
degree defining a smooth hypersurface $Z/K$. Indeed the prescribed
reduction gives a nonempty open set in the $v$-adic coefficient space.
The discriminant is a proper closed subset, and $K$ is dense in $K_v$.
The resulting family is projective, and it is flat since the equation
has nonzero reduction.

\par\phantomsection\label{res:6}\claim{Proposition 6.} The Frobenius module $P_X$ is a quotient of a
Frobenius-stable subspace of
\[
  H^d(Z)^{I_v}.
\]
This holds for any such smooth generic fibre.

\begin{proof}
The specialization map from the constant sheaf to nearby cycles, together
with proper base change \cite[Expos\'e XIII]{r24}, gives a multiplicative
Frobenius-equivariant map
\[
  s:H^*(Y)\longrightarrow H^*(Z)^{I_v}.
\]
More precisely, one first maps to the cohomology of the geometric generic
fibre. Equivariance and the trivial inertia action on the source put the
image in the invariants. No assertion about surjectivity onto the
invariants is needed.

In degree $2d$ this map is injective. Indeed $Y$ is geometrically integral,
so its geometric top cohomology is one-dimensional, by compactly supported
cohomology of the smooth open and the dimension bound on its complement.
The $d$th power of the hyperplane class maps to the corresponding nonzero
class of $Z$.

Let $W=(f^*)^{-1}P_X\subset H^d(Y)$. If $u\in W$ satisfies $s(u)=0$,
then for all $w\in W$ we have $s(u\smile w)=0$, hence $u\smile w=0$.
Thus $f^*u$ is orthogonal to $f^*W=P_X$. The pairing restricted to $P_X$
is nondegenerate. In fact $P_X$ is the orthogonal complement of
$hH^{d-2}(X)(-1)$, on which the pairing is nondegenerate by hard Lefschetz.
Consequently $f^*u=0$. We have proved that
\[
  s(W)\longrightarrow P_X,\qquad s(u)\longmapsto f^*u
\]
is well defined, surjective and Frobenius-equivariant.
\end{proof}

\par\phantomsection\label{res:7}\claim{Lemma 7.} One can choose the lift $Z$ so that the primitive middle
cohomology is either zero or absolutely irreducible under $G_K$.

\begin{proof}
Let $S$ be the open subset parametrizing smooth hypersurfaces in the
projective space of equations of the given degree over $K$. Its universal
primitive local system is geometrically absolutely irreducible if nonzero.
Recall the argument in characteristic zero. View the hypersurfaces as
hyperplane sections of a Veronese variety. For degree one there is no
primitive middle part.
\newpage
\noindent In the other degrees the vanishing cycles from ordinary quadratic
degenerations span the orthogonal complement of the ambient cohomology,
by Lefschetz theory. This complement is the primitive part by weak
Lefschetz. The cycles are conjugate up to sign under the full parameter
monodromy, since the open locus in the dual hypersurface parametrizing
sections with a single ordinary double point and no other singularities
is irreducible. A nonzero invariant subspace contains a vector pairing
nontrivially with some vanishing cycle by nondegeneracy. Applying the
Picard--Lefschetz formula and subtracting the vector puts that cycle in
the subspace, and hence puts all of them there. Comparison with complex
cohomology gives the same conclusion over $\overline{\Q}_\ell$
\cite[Expos\'es XIV, XV, XVII and XVIII]{r24}.

Write $G$ for the compact arithmetic image of the fundamental group of $S$.
A compact subgroup of $\GL_n(\Q_\ell)$ has an open normal topologically
finitely generated pro-$\ell$ subgroup $N$, by taking a sufficiently deep
congruence subgroup in a stable lattice and using the closed subgroup
theorem for $\ell$-adic Lie groups \cite{r9}. Its Frattini subgroup $\Phi(N)$
is characteristic and open. Any closed subgroup of $G$ surjecting onto
$G/\Phi(N)$ meets $N$ in a subgroup surjecting onto $N/\Phi(N)$,
hence contains $N$ and is $G$.

Apply Hilbert irreducibility with weak approximation \cite{r22} to the connected
finite \'etale cover corresponding to $G/\Phi(N)$. The prescribed
reduction is a nonempty local open condition, using an affine coefficient
chart about the given special equation. We obtain a $K$-point of $S$ in
that open with connected fibre in the cover. Its decomposition group
surjects onto the finite quotient and thus has full compact image.
This proves the lemma.
\end{proof}

\begin{proof}[{Proof of Theorem~2}]
First consider a finite field $\F_q$. We prove by induction on dimension
that geometric Frobenius on every $H^{2j}(X)$ is semisimple at $q^j$.
The assertion descends from finite extensions by the simple-root argument
in Section~\hyperref[sec:4]{4}, allowing reduction to geometrically integral components.
In degree zero it follows from the permutation action. For $2j<d=\dim X$,
weak Lefschetz injects this group into the cohomology of a smooth
hyperplane section after a finite extension, and induction applies.
Degrees $2j>d$ follow from those below the middle by hard Lefschetz
\cite[4.1.1]{r8}, since each multiplication by the hyperplane class shifts the
distinguished eigenvalue by a factor $q$ when twists are removed.

Only $2j=d>0$ remains. The Lefschetz decomposition is
\[
  H^d(X)=P_X\oplus hH^{d-2}(X)(-1).
\]
Choose $h$ as in Proposition~\hyperref[res:3]{3}. The second summand has already been
treated. Over a finite extension, still denoted by $\F_q$, use
Proposition~\hyperref[res:6]{6} with the lift of Lemma~\hyperref[res:7]{7}. Weak and hard Lefschetz on the
smooth hypersurface $Z$ split $H^d(Z)$ into its primitive part and the
ambient Tate line. On the inertia invariants of the first summand we
have semisimplicity at $q^j$ by (F) if it is nonzero. On the second
Frobenius acts by the scalar $q^j$. By Proposition~\hyperref[res:6]{6}, Frobenius is
therefore semisimple at $q^j$ on $P_X$. This finishes the induction.

Apply this to $X\times X$. The endomorphism argument in Section~\hyperref[sec:4]{4} gives
semisimplicity in every degree over the finite field, and Fu's argument
gives the conclusion over finitely generated fields of positive
characteristic.
\end{proof}

\section{A linear comparison in characteristic zero}\label{sec:7}
In Section~\hyperref[sec:2]{2} we used the semisimplicity conclusion of the comparison
theorem at every prime. There is also a way to pass from 2 to all
primes using only linear equations on the image. For related comparison
results under different hypotheses see Goel \cite{r11,r12}, Barez \cite{r3} and,
in the projective case, Henriksson \cite{r13}.

\newpage
\paragraph{(D) Dyadic comparison.}
For a polarizable pure subobject of the degree-$d$ cohomology of a smooth
affine $d$-fold over a number field, presented compatibly in Betti,
de Rham and dyadic \'etale realizations as in \cite[Definition 6.7]{r18}, the
identity component of dyadic algebraic monodromy is the Mumford--Tate
group over $\Q_2$. We need only the image of primitive middle cohomology
under restriction to the complement of a smooth hyperplane section.

\paragraph{(L) Linear relations.}
Fix a smooth projective variety over a number field $K\subset\mathbb{C}$
and one degree $i$. In suitable bases of size $n$ at all primes, the
actions $\rho_\ell$ admit a common space $R\subset M_n(\Q)^\vee$ such that
\[
  R\otimes\Q_\ell=
  \{f\in M_n(\Q_\ell)^\vee:f(\rho_\ell(g))=0\text{ for all }g\in G_K\}.
\]

\par\phantomsection\label{res:8}\claim{Proposition 8.} Assume (D) and (L). Then the conclusion of
Theorem~\hyperref[res:1]{1} holds in characteristic zero.

\begin{proof}
First let $K$ be a number field and take $\ell=2$. We may replace $K$
by a finite extension. If the restriction to a finite-index subgroup
is semisimple, an equivariant retraction onto a given $G_K$-submodule
can be averaged over cosets to make it $G_K$-equivariant. This also
permits treating geometric components separately.

Induct on $d=\dim X$. In dimension zero the action factors through a
finite group. For $d>0$ choose a smooth hyperplane section $Y$ with
class $h$ and put $U=X\setminus Y$. As before, weak and hard Lefschetz
reduce the question to the primitive middle cohomology. The Gysin sequence,
weak Lefschetz in degree $d-2$ and the projection formula give
\[
  \ker\bigl(H^d(X)\to H^d(U)\bigr)
  =\im\bigl(H^{d-2}(Y)(-1)\to H^d(X)\bigr)=hH^{d-2}(X)(-1).
\]
Here negative degrees are zero. Hence $P_X$ embeds in the top ordinary
cohomology of the smooth affine $d$-fold $U$. These maps are compatible
in the Betti, algebraic de Rham and \'etale realizations. Strictness
gives the induced Hodge filtration. This gives the presentation by a
smooth affine family required by \cite[Definitions 6.5 and 6.7]{r18}, with base
a point, the unit object as anchor, compactification $X$ and smooth
boundary $Y$.

The primitive Hodge structure is pure and polarizable. A rational subspace
invariant under its Mumford--Tate group is a Hodge substructure. Its
orthogonal complement for the polarization is again a Hodge substructure,
hence invariant. The group thus has a faithful semisimple representation
and is reductive. By (D) the connected dyadic algebraic monodromy group
is reductive as well. Averaging over the component group gives
semisimplicity at 2 on $P_X$. Induction now gives it in every degree.

Now fix a degree $i$ and use (L). Write $A=R^\perp\subset M_n(\Q)$.
By duality in a finite-dimensional vector space,
\[
  A\otimes\Q_\ell=\operatorname{span}_{\Q_\ell}\{\rho_\ell(g):g\in G_K\}.
  \tag{13}\label{eq:13}
\]
The right side is a unital associative algebra. Consequently $A$ itself
is one, by checking the identity and the products of rational basis
elements after extension to $\Q_2$. We may assume $n>0$. At 2 the
natural module is semisimple for this algebra because its submodules
are exactly the invariant subspaces of the group. It is faithful, so
the Jacobson radical, which annihilates every simple module, vanishes.
Now $\operatorname{rad}(A)\otimes\Q_2$ is a nilpotent ideal in
$A\otimes\Q_2$, hence zero. Faithful flatness gives
$\operatorname{rad}(A)=0$. Since $\Q$ is perfect, the finite-dimensional
semisimple algebra $A$ is separable. Equation \eqref{eq:13} thus gives a semisimple
algebra for every prime. Its natural module is completely reducible,
which proves the number-field assertion.

The specialization argument of Section~\hyperref[sec:2]{2} now applies. Alternatively, one
can take the Frattini quotient used in Lemma~\hyperref[res:7]{7}. Connectedness of the
fibre of the corresponding cover then gives a closed point with the
entire compact image.
\end{proof}

\newpage
\paragraph{The point comparison.}
Apply \cite[Theorem 15.3]{r18} to the presentation in the proof of Proposition~\hyperref[res:8]{8}. At a point the geometric level condition is automatic. Choose the primitive Betti lattice modulo torsion and use comparison at $2$. The stabilizer of the lattice at $2$ and the kernel of reduction modulo four are open. After a finite extension the arithmetic image therefore preserves this lattice and acts trivially modulo four. One may adjoin the Tate line and include $\sqrt{-1}$ in the field as in \cite[\S15]{r18}. Projection to the primitive factor gives (D) for this subobject since algebraic group images are closed and the Mumford--Tate group on a summand is the image of the joint group. Finite extension does not alter the connected monodromy group.

\paragraph{The linear equations.}
The \href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/lean/OAI/NumberTheory/Transcendence/MumfordTate/G/NativeDefs.lean#L59-L62}{monodromy assertion} of \cite{r17} gives a common defining ideal in the entries $x$ of a matrix and $y$ of its inverse. In the bases of Section~\hyperref[sec:2]{2} there is an ideal $I\subset\Q[x,y]$ such that
\[
 \{f\in\Q_\ell[x,y]:f(\rho_\ell(g),\rho_\ell(g)^{-1})=0\text{ for every }g\in G_K\}=I\Q_\ell[x,y]
\]
for each prime $\ell$. Compare \cite[\S2]{r3} for the affine case. Taking the kernel of $M_n(\Q)^\vee\to\Q[x,y]/I$, $f\mapsto f(x)$, and using flat base change gives (L). In particular, \eqref{eq:13} compares the spans of the images without identifying individual matrices at different primes.

\par\hypertarget{formal}{}\paragraph{Formal proof.}
Theorem~\hyperref[res:1]{1} is stated in Lean as \code{Semisimplicity.UP0626}. Fields and schemes lie in universe zero. The proof follows Sections~\hyperref[sec:2]{2}--\hyperref[sec:4]{4}, using the affine line argument for geometric semisimplicity, finite coefficients in the pencil argument and the retraction proof of the passage to finitely generated fields. The Lean sources deduce Theorem~\hyperref[res:1]{1} from the weight--monodromy theorem of \cite{r7}. The final declaration applies this implication to the published Lean proof in \cite{r7}. The two parts were checked separately. We verified the final application by comparing the proof records. We have not run the kernel on the combined proof in a single pass.

Section~\hyperref[sec:3]{3} gives the rational Leray calculation to explain the argument with finite coefficients. The alternative proof with Zariski closures in Section~\hyperref[sec:4]{4} and the reductions in Sections~\hyperref[sec:5]{5}--\hyperref[sec:7]{7} are not formalized in full. In particular, the general construction of the ordered secants and the descent of primitive classes, the choice of the smoothing by Picard--Lefschetz theory and the application of the dyadic comparison are arguments on paper.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.

\begingroup
\fontsize{10.3}{12.8}\selectfont

\endgroup
\end{document}